\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\up}[2]{{}^{#1}#2}
\newcommand{\wh}[1]{\widehat{#1}}

\title[Torsion in partially commutative soluble groups]{Torsion in partially commutative soluble groups}
\author{Chris Ozols}
\date{December 24, 2026}
\subjclass[2020]{20F16 (primary), 20F36, 20E10 (secondary)}
\keywords{partially commutative group, right-angled Artin group, soluble group, derived series, torsion, Kourovka Notebook}

\begin{document}

\begin{abstract}
For a finite graph $\Gamma$, let $A_\Gamma$ be the right-angled Artin group with defining graph $\Gamma$. The quotient of $A_\Gamma$ by the $n$th term of its derived series is the partially commutative group with defining graph $\Gamma$ in the variety of soluble groups of derived length at most $n$. We show that for every $n\ge3$ there is a finite graph for which this quotient has derived length exactly $n$ and contains an element of order two. This answers Problem 20.103 of the Kourovka Notebook, posed by E.~I.~Timoshenko, in the negative. For $n=3$ our graph has 19 vertices, and this case has been checked in Lean~4. The proof was found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Gamma$ be a finite simple graph. The \emph{right-angled Artin group}, or \emph{partially commutative group}, with defining graph $\Gamma$ is the group $A_\Gamma$ generated by the vertices of $\Gamma$, subject only to the relations $uv=vu$ for all pairs of adjacent vertices $u,v$; see \cite{Cha07}. For a group $H$ let $H=H^{(0)}\ge H^{(1)}\ge H^{(2)}\ge\cdots$ be its derived series, and write $H',H'',H'''$ for $H^{(1)},H^{(2)},H^{(3)}$. The group with the same presentation in the variety of soluble groups of derived length at most $n$ is
\[
 G_{\Gamma,n}=A_\Gamma/A_\Gamma^{(n)} .
\]
The Kourovka Notebook~\cite{Kou} calls it a partially commutative soluble group of derived length $n$. Its derived length can be smaller than $n$, for example if $\Gamma$ is a complete graph. In our examples it is exactly $n$. Problem 20.103 of the Notebook, posed by E.~I.~Timoshenko, reads as follows.
\begin{quote}
Let $G_\Gamma$ be a partially commutative soluble group of derived length $n\ge3$ with defining graph $\Gamma$ (the definition is similar to the case of $n=2$, see 17.104). Is $G_\Gamma$ a torsion-free group?
\end{quote}
Problem 17.104, posed by V.~N.~Remeslennikov and E.~I.~Timoshenko, defines $G_{\Gamma,2}$ by the presentation above in the variety of metabelian groups. We prove the following.

\begin{theorem}\label{thm:three}
Let $\Gamma$ be the graph with $19$ vertices and $72$ edges described in Section~\ref{sec:graph}, and let $A=A_\Gamma$. Then $A''/A'''$ contains an element of order two. Hence $G_{\Gamma,3}$ has derived length exactly three and is not torsion-free.
\end{theorem}

\begin{theorem}\label{thm:all}
For every $n\ge3$ there is a graph $\Gamma_n$ with $19\cdot2^{\,n-3}$ vertices such that $G=G_{\Gamma_n,n}$ has derived length exactly $n$ and its last nontrivial derived subgroup $G^{(n-1)}$ contains an element of order two.
\end{theorem}

So the answer to Problem 20.103 is no for each value of $n$ that it allows. We make some remarks on the statement.

\begin{itemize}
\item For $n=2$ the situation is different. Timoshenko~\cite{Tim10} proved that partially commutative metabelian groups are residually torsion-free nilpotent (this is Theorem~1.1 in the arXiv version of the survey~\cite{PT21}), so they are torsion-free. In particular $A_\Gamma'/A_\Gamma''$ is torsion-free for every $\Gamma$. Timoshenko later gave an explicit basis of this group~\cite{Tim21}.
\item There are graphs for which $G_{\Gamma,n}$ is torsion-free for every $n$. The group $A_\Gamma'$ is free if and only if $\Gamma$ is chordal, by a theorem of Servatius, Droms and Servatius~\cite{SDS89}. If $\Gamma$ is chordal, then $A_\Gamma^{(k)}/A_\Gamma^{(k+1)}$ is free abelian for each $k\ge0$, and so $G_{\Gamma,n}$ is torsion-free. This includes the free soluble groups, for which $\Gamma$ has no edges.
\item Torsion was known in the analogous groups for some other varieties. As noted in \cite{PT21}, the free centre-by-metabelian groups of rank at least four have elements of finite order, by a result of C.~K.~Gupta~\cite{Gup73}.
\end{itemize}

We do not know which graphs $\Gamma$ give torsion-free groups, or whether $G_{\Gamma,n}$ can have elements of odd prime order. Henriksson~\cite{Hen26} recently gave a negative answer, for $n=3$, to the companion Problem 19.95 about centralizers of vertices in the same groups. That paper does not discuss torsion.

\subsection*{Outline}
Let $B$ be a right-angled Artin group, and choose some subgroups $C_1,\dots,C_m$ of $B$ generated by vertices. In Section~\ref{sec:transfer} we add to the graph of $B$ one new vertex for each $C_r$, adjacent to the vertices that generate $C_r$, and let $A$ be the resulting group. We show that $A''/A'''$ has an element of order two if the quotient $M$ of $B''/B'''$ by the images of all conjugates of the groups $C_r''$ has one. So it suffices to find an element of order two in $M$, which is easier because $M$ satisfies many explicit relations.

In Sections~\ref{sec:relations} and~\ref{sec:detector} we do this for a group $B$ with $16$ generators and three subgroups. The relations produce three elements $\zeta_1,\zeta_2,\zeta_3$ of $M$ such that the sum of any two of them is zero. It follows that $2\zeta_i=0$ for each $i$. These three equations alone do not force the elements to vanish, since over $\F_2$ they have the solution $\zeta_1=\zeta_2=\zeta_3=1$. To show that $\zeta_1$ is nonzero, we construct a homomorphism from $M$ to $\F_2$ that does not vanish on it. In Section~\ref{sec:doubling} we pass from $n$ to $n+1$ by embedding any right-angled Artin group as a retract in the derived subgroup of another one.

\subsection*{Conventions}
We write $\up ab=aba^{-1}$ and $[a,b]=aba^{-1}b^{-1}$. Hence
\begin{equation}\label{eq:comm}
 [ab,c]=\up a{[b,c]}\,[a,c],\qquad [a,bc]=[a,b]\,\up b{[a,c]} .
\end{equation}
If $S$ is a set of vertices of a graph $\Delta$, then the subgroup of $A_\Delta$ generated by $S$ is the right-angled Artin group on the induced subgraph, and it is a retract of $A_\Delta$: map all other vertices to $1$. If $H$ is a retract of a group $K$, then $H\cap K^{(k)}=H^{(k)}$ for all $k\ge0$. We use these facts without further mention.

If $u$ and $v$ are distinct nonadjacent vertices of $\Gamma$, then their images in $G_{\Gamma,n}$ do not commute for $n\ge2$. To see this, map $u$ and $v$ to the standard generators $\left(\begin{smallmatrix}1&1&0\\0&1&0\\0&0&1\end{smallmatrix}\right)$ and $\left(\begin{smallmatrix}1&0&0\\0&1&1\\0&0&1\end{smallmatrix}\right)$ of the integral Heisenberg group, which is metabelian, and map the other vertices to $1$. So two distinct vertices commute in $G_{\Gamma,n}$ exactly when they are adjacent, as Problem 17.104 requires.

\section{The graph}\label{sec:graph}

Let
\[
 \begin{gathered}
 E=\{e_1,e_2\},\qquad F=\{f_1,f_2\},\qquad D=E\sqcup F\sqcup\{p_1,p_2,q_1,q_2\},\\
 X=\{x_1,x_2,x_3,x_4\},\qquad Y=\{y_1,y_2,y_3,y_4\}.
 \end{gathered}
\]
Let $B$ be the right-angled Artin group with vertex set $D\sqcup X\sqcup Y$ in which $D$ is a clique, $X\cup Y$ is an independent set, and the edges between $D$ and $X\cup Y$ are given by the following lists of neighbors in $D$:
\[
 x_1:\ F\cup\{p_1\},\qquad x_2:\ E\cup\{p_2\},\qquad y_1:\ F\cup\{q_1\},\qquad y_2:\ E\cup\{q_2\},
\]
while $x_3,x_4,y_3,y_4$ have no neighbors. Let $C_X,C_Y,C_Z$ be the subgroups of $B$ generated by $D\cup X$, $D\cup Y$ and $X\cup Y$, respectively.

The graph $\Gamma$ of Theorem~\ref{thm:three} is obtained by adding three pairwise nonadjacent vertices $t_X,t_Y,t_Z$, whose sets of neighbors are $D\cup X$, $D\cup Y$ and $X\cup Y$. It has $16+3=19$ vertices and $28+12+(12+12+8)=72$ edges.

\section{From a quotient of \texorpdfstring{$B''/B'''$}{B''/B'''} to \texorpdfstring{$A''/A'''$}{A''/A'''}}\label{sec:transfer}

\begin{proposition}\label{prop:transfer}
Let $B$ be the right-angled Artin group on a finite graph $\Delta$, and let $C_1,\dots,C_m$, $m\ge1$, be the subgroups of $B$ generated by sets $\Delta_1,\dots,\Delta_m$ of vertices. Let $A$ be the right-angled Artin group on the graph obtained from $\Delta$ by adding pairwise nonadjacent vertices $t_1,\dots,t_m$, where the neighbors of $t_r$ are the elements of $\Delta_r$. Let $V=B''/B'''$, written additively, and let $J$ be the subgroup of $V$ generated by the images of the groups $bC_r''b^{-1}$ for all $b\in B$ and all $r$. If $V/J$ has an element of order two, then so does $A''/A'''$.
\end{proposition}

The proof uses the following lemma.

\begin{lemma}\label{lem:multiple}
Let $U$ be a metabelian group and let $s_1,\dots,s_k\in U$ be elements of infinite order, $k\ge1$. Then there is an element $\lambda=\sum_{u\in U}n_uu$ of $\Z[U]$ that lies in the left ideal $\Z[U](s_i-1)$ for every $i$ and has at least one odd coefficient $n_u$.
\end{lemma}

\begin{proof}
Soluble groups are amenable. By F{\o}lner's criterion there is a nonempty finite set $\Omega\subset U$ such that for each $i$ more than $(1-\frac1k)|\Omega|$ elements $u\in\Omega$ satisfy $us_i\in\Omega$. Let $\mathcal D_i\subset\Q\Omega$ be the span of the elements $us_i-u$ with $u,us_i\in\Omega$. Join $u$ and $us_i$ by an edge for each such $u$. Since $s_i$ has infinite order, the resulting graph on $\Omega$ is a disjoint union of paths, so these elements are linearly independent. Hence $\mathcal D_i$ has codimension less than $|\Omega|/k$ in $\Q\Omega$, and $\bigcap_i\mathcal D_i\ne0$. Choose a nonzero element of this intersection and scale it so that its coefficients are integers with greatest common divisor one. Call the result $\lambda$. Then some coefficient of $\lambda$ is odd. For each $i$ the coefficients of $\lambda$ on each coset $u\spn{s_i}$ have sum zero, since this holds for the generators of $\mathcal D_i$. An integral combination of the elements $us_i^l$, $l\in\Z$, with coefficient sum zero is an integral combination of the elements $us_i^{l}(s_i-1)$. So $\lambda\in\Z[U](s_i-1)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Let $Q=A/A''$ and let $P\le Q$ be the image of $B$. The retraction $A\to B$ that maps each $t_r$ to $1$ induces a retraction $Q\to P$. Let $U$ be its kernel. Then $Q=U\rtimes P$, and each coset of $P$ in $Q$ contains exactly one element of $U$. For $b\in B$ let $s_{r,b}\in U$ be the image of $bt_rb^{-1}$. It has infinite order, because the exponent sum of $t_r$ defines a homomorphism $Q\to\Z$ that maps it to $1$. Let $J_{r,b}\le V$ be the image of $bC_r''b^{-1}$.

\emph{Step 1: a subgroup of $A''/A'''$.} For $u\in U$ let $V_u$ be a copy of $V$, and write $[u,v]$ for the element $v$ of $V_u$. Put
\begin{equation}\label{eq:W}
 W=\Bigl(\bigoplus_{u\in U}V_u\Bigr)\Big/\bigl\langle\,[u,v]-[us_{r,b},v]\ :\ u\in U,\ 1\le r\le m,\ b\in B,\ v\in J_{r,b}\bigr\rangle .
\end{equation}
We claim that $W$ is isomorphic to a subgroup of $A''/A'''$. The group $A$ is an HNN extension of $B$ with stable letters $t_1,\dots,t_m$, where $t_r$ centralizes the associated subgroup $C_r$. Let $\mathcal T$ be its Bass--Serre tree. The vertices of $\mathcal T$ are the cosets $gB$, and the edges are the cosets $gC_r$, where $gC_r$ joins $gB$ to $gt_rB$. We restrict the action to $A''$. The stabilizers in $A''$ of $gB$ and $gC_r$ are $gB''g^{-1}$ and $gC_r''g^{-1}$. By the Mayer--Vietoris sequence for groups acting on trees \cite[Section~VII.9]{Bro82}, the group $H_1(A'';\Z)=A''/A'''$ has a subgroup isomorphic to the cokernel of
\[
 \bigoplus_{e}H_1(A''_e;\Z)\longrightarrow\bigoplus_{v}H_1(A''_v;\Z),
\]
where $e$ and $v$ run over representatives of the $A''$-orbits of edges and vertices. The map is the difference of the two maps induced by the inclusions of an edge stabilizer into the stabilizers of its ends, followed by conjugation by elements of $A''$ into the stabilizers of the chosen representatives.

The orbits of vertices correspond to $Q/P$, and hence to $U$. For $u\in U$ choose a lift $\tilde u\in A$, take $\tilde uB$ as the representative of its orbit, and identify $V_u$ with $H_1(\tilde uB''\tilde u^{-1};\Z)$ by mapping the class of $c\in B''$ to the class of $\tilde uc\tilde u^{-1}$. Let $g\in A$. We can write $g=a\tilde ub$ with $a\in A''$, $u\in U$ and $b\in B$. For $c\in B''$, the element $gcg^{-1}$ of the stabilizer of $gB$ then represents $[u,v]$, where $v$ is the class of $bcb^{-1}$ in $V$. Now let $c\in C_r''$, and consider the edge $gC_r$. At the end $gB$ the element $gcg^{-1}$ represents $[u,v]$ as above. For the other end, let $u'=us_{r,b}$. Both $\tilde ubt_rb^{-1}$ and the chosen lift $\tilde u'$ are lifts of $u'$, so $gt_r=a\,(\tilde ubt_rb^{-1})\,b=a'\tilde u'b$ for some $a'\in A''$. Since $t_r$ commutes with $c$, we have $gcg^{-1}=(gt_r)c(gt_r)^{-1}$, and at the end $gt_rB$ this element represents $[u',v]=[us_{r,b},v]$. Every triple $(u,r,b)$ occurs, for $g=\tilde ub$. Edges in the same $A''$-orbit give the same relations, because conjugation by an element of a stabilizer $A''_v$ acts trivially on $H_1(A''_v;\Z)$. So the cokernel is $W$.

\emph{Step 2: an element of order two in $W$.} Let $z\in V$ represent an element of order two in $V/J$. Then $z\notin J$, and $2z=v_1+\dots+v_k$ with $k\ge1$ and $v_i\in J_{r_i,b_i}$. Let $\lambda=\sum_un_uu$ be the element given by Lemma~\ref{lem:multiple} for the elements $s_i=s_{r_i,b_i}$ of the metabelian group $U$, and let $w\in W$ be the class of $\sum_un_u[u,z]$. Then
\[
 2w=\sum_{i=1}^k\sum_{u}n_u[u,v_i].
\]
For each $i$ we have $\lambda\in\Z[U](s_i-1)$. So $\sum_un_u[u,v_i]$ is an integral combination of elements $[us_i,v_i]-[u,v_i]$, which are zero in $W$. Hence $2w=0$. On the other hand, the quotient maps $V_u\to V/J$ define a homomorphism $W\to\bigoplus_{u\in U}V/J$, since $J_{r,b}\subseteq J$. The component of the image of $w$ at $u$ is the class of $n_uz$, which is nonzero if $n_u$ is odd. So $w\ne0$.
\end{proof}

From now on $B$ is the group defined in Section~\ref{sec:graph}, with the subgroups $C_X,C_Y,C_Z$. We put $V=B''/B'''$, define $J$ as in Proposition~\ref{prop:transfer} for these three subgroups, and let $M=V/J$. By the proposition, Theorem~\ref{thm:three} follows if $M$ has an element of order two.

\section{Relations in \texorpdfstring{$M$}{M}}\label{sec:relations}

Let $K$ be the preimage of $J$ in $B''$. It is a normal subgroup of $B$ that contains $B'''$, $C_X''$, $C_Y''$ and all conjugates of $C_Z''$, and $M=B''/K$. We write $M$ additively. Put
\[
 H_X=C_X'/C_X'',\qquad H_Y=C_Y'/C_Y'',\qquad R=\Z[H_X\times H_Y].
\]
Since $C_X'',C_Y''\le K$, the groups $H_X$ and $H_Y$ map to $B'/K$. The derived subgroup of $B'/K$ is the abelian group $M$, so $B'/K$ acts on $M$ by conjugation through the abelian group $B'/B''$. In particular the actions of $H_X$ and $H_Y$ on $M$ commute, and $M$ is an $R$-module. For $h\in H_X$ and $k\in H_Y$ we write $[h,k]\in M$ for the commutator of the images in $B'/K$.

Let $I$ be the ideal of $R$ generated by all products $(h-1)(k-1)$ with $h\in H_X$ and $k\in H_Y$.

\begin{lemma}\label{lem:phi}
There is a homomorphism of $R$-modules $\phi\colon I\to M$ such that $\phi((h-1)(k-1))=[h,k]$ for all $h\in H_X$ and $k\in H_Y$.
\end{lemma}

\begin{proof}
For $h,h'\in H_X$ and $k\in H_Y$ we have $h'(h-1)(k-1)=(h'h-1)(k-1)-(h'-1)(k-1)$, and similarly for multiplication by $k'\in H_Y$. So $I$ is spanned as an abelian group by the products $(h-1)(k-1)$. Those with $h\ne1$ and $k\ne1$ form a basis, as one sees from the coefficients at the elements $(h,k)$. Hence there is a unique additive map $\phi$ with the stated values on this basis, and the formula also holds if $h=1$ or $k=1$. By \eqref{eq:comm} we have, in additive notation, $[h'h,k]=h'\cdot[h,k]+[h',k]$ and $[h,k'k]=[h,k']+k'\cdot[h,k]$. This says that $\phi$ is $R$-linear.
\end{proof}

Let $\fa=\ker\phi$, which is an ideal of $R$.

\subsection*{States and commutators}
A \emph{state} is a quadruple $s=(i,j,p,q)$ with $i,j\in\{0,1,2,3\}$ and $p,q\in\{0,1\}^2$. We fix a bijection between $\{0,1,2,3\}$ and $\{0,1\}^2$ that maps $0$ to $(0,0)$, and use it to regard $i$ as a pair of exponents for $e_1,e_2$ and $j$ as a pair of exponents for $f_1,f_2$. The pairs $p$ and $q$ are exponents for $p_1,p_2$ and $q_1,q_2$. We write $0$ for the pair $(0,0)$. Let $d_s\in B$ be the product of the elements of $D$ with these exponents. The factors commute. In $H_X$ we consider the classes
\[
 h_s=\up{d_s}{[x_2,x_1]},\qquad m_s=\up{d_s}{[x_4,x_3]},
\]
and in $H_Y$ the classes
\[
 k_s=\up{d_s}{[y_2,y_1]},\qquad n_s=\up{d_s}{[y_4,y_3]}.
\]

\begin{lemma}\label{lem:rel}
\textup{(a)} For every state $s$, the products $(h_s-1)(k_s-1)$, $(h_s-1)(n_s-1)$ and $(m_s-1)(k_s-1)$ lie in $\fa$.

\textup{(b)} Let $a,b,c$ be in the subgroup generated by $D$, and suppose that $a$ commutes with $x_1$ and $b$ commutes with $x_2$. Put $h=[x_2,x_1]$. Then
\[
 \up{abc}h\cdot\up ch=\up{ac}h\cdot\up{bc}h\qquad\text{in }H_X .
\]
The same holds in $H_Y$ with $y_1,y_2$ instead of $x_1,x_2$.
\end{lemma}

\begin{proof}
(a) The four elements $\up{d_s}{[x_2,x_1]}$, $\up{d_s}{[x_4,x_3]}$, $\up{d_s}{[y_2,y_1]}$, $\up{d_s}{[y_4,y_3]}$ of $B$ lie in $d_sC_Z'd_s^{-1}$. Commutators of elements of this group lie in $d_sC_Z''d_s^{-1}\le K$. So $\phi$ maps the products to zero.

(b) The subgroup generated by $D$ is abelian, so the general case follows from the case $c=1$ by conjugation by $c$. Let $c=1$. We compute in $C_X/C_X''$, whose derived subgroup is abelian. Since $b$ commutes with $x_2$, and $a$ commutes with $x_1$, we have $\up{ab}h=[\up ax_2,\up bx_1]$, $\up ah=[\up ax_2,x_1]$ and $\up bh=[x_2,\up bx_1]$. Write $\up ax_2=lx_2$ and $\up bx_1=rx_1$, where $l$ and $r$ lie in the derived subgroup. By \eqref{eq:comm},
\[
 \begin{gathered}
 {}[lx_2,x_1]=[x_2,x_1][l,x_1],\qquad [x_2,rx_1]=[x_2,r][x_2,x_1],\\
 [lx_2,rx_1]=[x_2,rx_1][l,rx_1]=[x_2,r][x_2,x_1][l,x_1].
 \end{gathered}
\]
The claim follows.
\end{proof}

\subsection*{An element killed by two}
Let $\pi$ be the permutation of $\{0,1,2,3\}$ that fixes $0$ and maps $1\mapsto2\mapsto3\mapsto1$. Let
\[
 S_Y=\{(i,i,p,0):p\ne0\},\qquad S_X=\{(\pi(j),j,0,q):q\ne0\}
\]
be two sets of states. They are disjoint and have $12$ elements each. Put
\[
 L=\prod_{s\in S_Y}(n_s-1)\prod_{s\in S_X}(m_s-1)\in R,\qquad \fb=\{r\in R:Lr\in\fa\}.
\]
Then $\fb$ is an ideal of $R$ that contains $\fa$. We work in $R/\fb$. By Lemma~\ref{lem:rel}(a) we have $L(h_s-1)\in\fa$ for $s\in S_Y$ and $L(k_s-1)\in\fa$ for $s\in S_X$. Hence, in $R/\fb$,
\begin{equation}\label{eq:one}
 h_s=1\ \text{ for }s\in S_Y,\qquad k_s=1\ \text{ for }s\in S_X .
\end{equation}
Write $h_{ij}=h_{(i,j,0,0)}$ and $k_{ij}=k_{(i,j,0,0)}$. The vertex $p_1$ commutes with $x_1$, and $p_2$ commutes with $x_2$. So Lemma~\ref{lem:rel}(b), with $a=p_1$, $b=p_2$ and $c=d_{(i,i,0,0)}$, gives
\[
 h_{(i,i,(1,1),0)}\,h_{ii}=h_{(i,i,(1,0),0)}\,h_{(i,i,(0,1),0)} .
\]
By \eqref{eq:one}, three of the four factors are $1$ in $R/\fb$, so the fourth is $1$ too. The same argument applies to the elements $k_{\pi(j),j}$, with $q_1,q_2$ and $y_1,y_2$. Hence
\begin{equation}\label{eq:diag}
 h_{ii}=1,\qquad k_{\pi(j),j}=1\qquad\text{in }R/\fb,\ \text{for all }i,j .
\end{equation}

Next we apply Lemma~\ref{lem:rel}(b) with $c=1$, with $a$ in the subgroup generated by $F$, and with $b$ in the subgroup generated by $E$. This gives $h_{ij}h_{00}=h_{i0}h_{0j}$ and $k_{ij}k_{00}=k_{i0}k_{0j}$. Put
\[
 \alpha_i=h_{i0}h_{00}^{-1},\qquad \beta_j=h_{0j}^{-1},\qquad \gamma_i=k_{i0}k_{00}^{-1},\qquad \delta_j=k_{0j}^{-1}.
\]
Then $h_{ij}=\alpha_i\beta_j^{-1}$ and $k_{ij}=\gamma_i\delta_j^{-1}$, and $\alpha_0=\gamma_0=1$. By \eqref{eq:diag} we have $\beta_j=\alpha_j$ and $\delta_j=\gamma_{\pi(j)}$ in $R/\fb$. By Lemma~\ref{lem:rel}(a) the product $(h_{ij}-1)(k_{ij}-1)$ is zero in $R/\fb$. We multiply it by the unit $\beta_j\delta_j$ and obtain
\begin{equation}\label{eq:quad}
 (\alpha_i-\alpha_j)(\gamma_i-\gamma_{\pi(j)})=0\qquad\text{in }R/\fb,\ \text{for all }i,j .
\end{equation}
Let $\eta_{ij}=(\alpha_i-1)(\gamma_j-1)\in I$. This is zero if $i=0$ or $j=0$. Equation \eqref{eq:quad} says that
\[
 \eta_{i,i}-\eta_{i,\pi(j)}-\eta_{j,i}+\eta_{j,\pi(j)}=0\qquad\text{in }R/\fb .
\]
Taking $j=0$ gives $\eta_{i,i}=0$, and taking $i=0$ gives $\eta_{j,\pi(j)}=0$. Therefore $\eta_{i,\pi(j)}+\eta_{j,i}=0$ for all $i,j$. The pairs $(i,j)=(3,1),(1,2),(2,3)$ give
\[
 \eta_{32}+\eta_{13}=0,\qquad \eta_{13}+\eta_{21}=0,\qquad \eta_{21}+\eta_{32}=0\qquad\text{in }R/\fb .
\]
Put $\zeta_1=\phi(L\eta_{13})$, $\zeta_2=\phi(L\eta_{21})$ and $\zeta_3=\phi(L\eta_{32})$. By the three equations, the sum of any two of these elements of $M$ is zero, so $2\zeta_i=0$ for each $i$. We work with the first one and write
\begin{equation}\label{eq:zeta}
 \zeta=\zeta_1=\phi(L\eta_{13})\in M .
\end{equation}
Thus $2\zeta=0$.

\section{A homomorphism that detects \texorpdfstring{$\zeta$}{zeta}}\label{sec:detector}

In this section we construct a homomorphism $f\colon M\to\F_2$ with $f(\zeta)=1$.

\subsection*{Labelled paths}
Let $H$ be the right-angled Artin group on a finite graph with vertex set $\mathcal V$, and let $\Lambda$ be a group. The generators of $H$ act on $\Z^{\mathcal V}$ by unit steps. So a word in the generators and their inverses describes a path from any given starting point $z\in\Z^{\mathcal V}$, and its end is $z+\bar g$, where $\bar g$ is the image in $\Z^{\mathcal V}=H/H'$ of the element $g$ given by the word. Suppose that for each $v\in\mathcal V$ and each $z\in\Z^{\mathcal V}$ a label in $\Lambda$ is given for the positive $v$-step that starts at $z$. The reverse step gets the inverse label, and the label of a path is the product of the labels of its steps, in order.

\begin{lemma}\label{lem:paths}
Suppose that for any two adjacent vertices $u,v\in\mathcal V$ the label of a positive $u$-step from $z$ does not depend on the coordinate $z_v$, the label of a positive $v$-step from $z$ does not depend on $z_u$, and the labels of the $u$-step and the $v$-step from the same point commute. Then the label $\theta_z(g)$ of the path from $z$ given by a word for $g\in H$ depends only on $z$ and $g$. We have $\theta_z(gg')=\theta_z(g)\,\theta_{z+\bar g}(g')$ for all $g,g'\in H$. In particular the restriction of $\theta_z$ to $H'$ is a homomorphism, and $\theta_z(gcg^{-1})=\theta_z(g)\,\theta_{z+\bar g}(c)\,\theta_z(g)^{-1}$ for $c\in H'$ and $g\in H$.
\end{lemma}

\begin{proof}
Two words represent the same element of $H$ if and only if they are related by insertions and deletions of pairs $vv^{-1}$ and $v^{-1}v$ and by exchanges $uv\leftrightarrow vu$ for adjacent $u,v$. The first kind of move does not change the label, and by assumption neither does the second. The formula for a product is clear, and the last statement follows from it, since $\bar c=0$ and $\theta_{z+\bar g}(g^{-1})=\theta_z(g)^{-1}$.
\end{proof}

\subsection*{The ring and the functional}
Let $S=S_X\cup S_Y$, a set of $24$ states. Let $T$ be the commutative $\F_2$-algebra generated by $a_1,a_2,a_3$, $b_1,b_2,b_3$ and $\varepsilon_s$ for $s\in S$, with the defining relations
\[
 a_ia_j=0,\qquad b_ib_j=0\qquad(1\le i,j\le3),\qquad \varepsilon_s^2=0\qquad(s\in S).
\]
Put $a_0=b_0=0$ and $\omega=\prod_{s\in S}\varepsilon_s$. The monomials in the generators that are not zero by these relations form a basis of $T$. Let $\ell\colon T\to\F_2$ be the linear map whose value is the sum of the three coefficients at the monomials
\[
 \omega a_1b_3,\qquad \omega a_2b_1,\qquad \omega a_3b_2 .
\]

\begin{lemma}\label{lem:ell}
For all $t\in T$ and all $i,j\in\{0,1,2,3\}$ we have $\ell\bigl(t\,(a_i+a_j)(b_i+b_{\pi(j)})\bigr)=0$.
\end{lemma}

\begin{proof}
Any product of $a_rb_{r'}$ with another $a$ or $b$ is zero, so only the coefficient of $\omega$ in $t$ matters. We may therefore assume $t=\omega$. The three monomials in the definition of $\ell$ are $\omega a_rb_{r'}$ with $r\ne0$ and $r'=\pi^{-1}(r)$. In the expansion
\[
 a_ib_i+a_ib_{\pi(j)}+a_jb_i+a_jb_{\pi(j)}
\]
the first and the last term are not of this form. The second is of this form if and only if $i\neq0$ and $\pi(j)=\pi^{-1}(i)$, and the third if and only if $j\ne0$ and $i=\pi^{-1}(j)$. Since $\pi^3=1$ and $\pi(0)=0$, these two conditions are equivalent. So $\ell$ takes the value $0$ or $1+1=0$.
\end{proof}

Let $\Aff(T)$ be the group of pairs $(v,d)$ with $v\in T^\times$ and $d\in T$. The multiplication is given by $(v,d)(v',d')=(vv',d+vd')$. The elements $(1,d)$ are called translations. They form an abelian normal subgroup with abelian quotient $T^\times$, and
\begin{equation}\label{eq:aff}
 (v,d')(1,d)(v,d')^{-1}=(1,vd),\qquad [(v,d),(v',d')]=\bigl(1,\ (1-v')d+(v-1)d'\bigr).
\end{equation}
The maps $\lambda_X(v)=(v,v-1)$ and $\lambda_Y(v)=(v,0)$ are homomorphisms $T^\times\to\Aff(T)$.

\subsection*{The labels}
For $z\in\Z^{D\sqcup X\sqcup Y}$ define the state of $z$ as follows. Give each $d\in D$ the exponent $1$ if $z_d>0$ and $0$ otherwise, and let $s=(i,j,p,q)$ be the corresponding state. For a vertex $v\in X\cup Y$ we define an element $\kappa_v(s)\in T$ by
\begin{align*}
 \kappa_{x_1}(s)&=a_i,&\kappa_{x_2}(s)&=a_j &&\text{if }q=0,\\
 \kappa_{y_1}(s)&=b_i,&\kappa_{y_2}(s)&=b_{\pi(j)} &&\text{if }p=0,\\
 \kappa_{x_3}(s)&=\varepsilon_s &&&&\text{if }s\in S_X,\\
 \kappa_{y_3}(s)&=\varepsilon_s &&&&\text{if }s\in S_Y,
\end{align*}
and $\kappa_v(s)=0$ in all other cases. In particular $\kappa_{x_4}=\kappa_{y_4}=0$. Since $\kappa_v(s)^2=0$, the element $1+\kappa_v(s)$ is a unit of $T$.

We call $x_1,x_2$ partners, and likewise $x_3,x_4$, $y_1,y_2$ and $y_3,y_4$. Consider the positive $v$-step that starts at $z$. If $v\in D$, its label is $1$. If $v\in X\cup Y$ and $v'$ is the partner of $v$, the label is $1$ unless
\begin{equation}\label{eq:active}
 z_v=0\quad\text{and}\quad z_{v'}>0,
\end{equation}
and in that case it is $\lambda_X(1+\kappa_v(s))$ for $v\in X$ and $\lambda_Y(1+\kappa_v(s))$ for $v\in Y$, where $s$ is the state of $z$. We call the step \emph{active} if \eqref{eq:active} holds, and we also call its reverse active.

These labels satisfy the assumptions of Lemma~\ref{lem:paths} for the graph of $B$. There are no edges in $X\cup Y$, and steps in $D$ have label $1$. So we only have to check that the label of a step in the direction $v\in X\cup Y$ does not depend on the coordinates of the neighbors of $v$. The element $\kappa_{x_1}(s)$ depends only on $i$ and $q$, that is, on the coordinates of $e_1,e_2,q_1,q_2$, while the neighbors of $x_1$ are $f_1,f_2,p_1$. Similarly, $\kappa_{x_2}(s)$ depends on $j$ and $q$, and the neighbors of $x_2$ are $e_1,e_2,p_2$. The element $\kappa_{y_1}(s)$ depends on $i$ and $p$, and the neighbors of $y_1$ are $f_1,f_2,q_1$. The element $\kappa_{y_2}(s)$ depends on $j$ and $p$, and the neighbors of $y_2$ are $e_1,e_2,q_2$. The other vertices of $X\cup Y$ have no neighbors in $B$.

So we have homomorphisms $\theta_z\colon B'\to\Aff(T)$. They map $B''$ into the group of translations and $B'''$ to $1$. For $g\in B''$ let $f_0(g)=\ell(d)$, where $\theta_0(g)=(1,d)$. This is a homomorphism $B''\to\F_2$ that vanishes on $B'''$.

\begin{lemma}\label{lem:f}
The homomorphism $f_0$ vanishes on $K$. So it induces a homomorphism $f\colon M\to\F_2$.
\end{lemma}

\begin{proof}
Let $C$ be one of $C_X,C_Y,C_Z$. We have to show that $f_0(bgb^{-1})=0$ for $b\in B$ and $g\in C''$. We may assume that $g=[c,c']$ with $c,c'\in C'$, because such elements generate $C''$. Let $z=\bar b$. By Lemma~\ref{lem:paths} and \eqref{eq:aff}, if $[\theta_z(c),\theta_z(c')]=(1,d)$, then $\theta_0(bgb^{-1})=(1,vd)$ for some $v\in T^\times$. So it suffices to show that $\ell(td)=0$ for all $t\in T$.

The labels of all steps in the directions $D\cup X$ lie in the abelian group $\lambda_X(T^\times)$, and the labels of all steps in the directions $D\cup Y$ lie in the abelian group $\lambda_Y(T^\times)$. So $d=0$ if $C$ is $C_X$ or $C_Y$. Let $C=C_Z$. The paths of $c$ and $c'$ from $z$ are closed paths that use only steps in the directions $X\cup Y$, so the state $s=(i,j,p,q)$ is constant on them. We use the following observation.

\smallskip
\noindent($*$) \emph{Let $v,v'$ be partners. On a closed path, the number of active steps in the directions $v$ and $v'$ is zero if positive steps are counted with sign $+1$ and their reverses with sign $-1$.}

\smallskip
\noindent Indeed, this number is the total change along the path of the function that is $1$ at the points where both the $v$-coordinate and the $v'$-coordinate are positive, and $0$ elsewhere.

\emph{Case 1: $p=q=0$.} Then $s\notin S$, and only the directions $x_1,x_2,y_1,y_2$ can have nontrivial labels. These involve $1+a_i$, $1+a_j$, $1+b_i$ and $1+b_{\pi(j)}$. Let $\mathfrak m$ be the ideal of $T$ generated by $a_1,a_2,a_3,b_1,b_2,b_3$. Then $\mathfrak m^3=0$. We compute the label of a closed path modulo $\mathfrak m^2$ in both entries. By ($*$), the signed numbers of active steps in the directions $x_1$ and $x_2$ have sum zero, so they are congruent modulo $2$, and the same holds for $y_1$ and $y_2$. Hence the label is congruent to $(1+a+b,a)$, where $a$ is $0$ or $a_i+a_j$, and $b$ is $0$ or $b_i+b_{\pi(j)}$. Let $(1+a+b,a)$ and $(1+a'+b',a')$ be the elements obtained in this way for $c$ and $c'$. By \eqref{eq:aff}, and since $\mathfrak m^3=0$ and $aa'=0$, we have
\[
 d=(a'+b')a+(a+b)a'=ab'+a'b .
\]
This is $0$ or $(a_i+a_j)(b_i+b_{\pi(j)})$. By Lemma~\ref{lem:ell}, $\ell(td)=0$ for all $t\in T$.

\emph{Case 2: $s\in S_Y$.} Then $i=j$, $p\ne0$ and $q=0$. The elements $\kappa_{x_1}(s)$ and $\kappa_{x_2}(s)$ are both equal to $a_i$, the elements $\kappa_{y_1}(s)$, $\kappa_{y_2}(s)$ and $\kappa_{x_3}(s)$ are $0$, and $\kappa_{y_3}(s)=\varepsilon_s$. Modulo $\varepsilon_s$, the label of a closed path is a power of $\lambda_X(1+a_i)$ whose exponent is $0$ by ($*$). So $\theta_z(c)=(1+\varepsilon_sg_1,\varepsilon_sg_2)$ for some $g_1,g_2\in T$, and $\theta_z(c')$ has the same form. By \eqref{eq:aff}, $d$ is a multiple of $\varepsilon_s^2=0$.

\emph{Case 3: $s\in S_X$.} Then $i=\pi(j)$, $p=0$ and $q\ne0$. The elements $\kappa_{y_1}(s)$ and $\kappa_{y_2}(s)$ are both equal to $b_i$, the elements $\kappa_{x_1}(s)$, $\kappa_{x_2}(s)$ and $\kappa_{y_3}(s)$ are $0$, and $\kappa_{x_3}(s)=\varepsilon_s$. As in Case 2, we obtain $d=0$.

\emph{Case 4: all other states.} If $p\ne0$ and $q\neq0$, then $\kappa_v(s)=0$ for all $v$. If $p\neq0$ and $q=0$, then $\kappa_v(s)=0$ for all $v\in Y$, since $s\notin S_Y$. If $p=0$ and $q\ne0$, then $\kappa_v(s)=0$ for all $v\in X$, since $s\notin S_X$. So in each case all labels on the two paths lie in $\lambda_X(T^\times)$, or all lie in $\lambda_Y(T^\times)$. Hence $d=0$.
\end{proof}

\begin{lemma}\label{lem:value}
We have $f(\zeta)=1$. So $\zeta$ has order two in $M$.
\end{lemma}

\begin{proof}
The homomorphism $\theta_0$ maps $C_X'$ into the abelian group $\lambda_X(T^\times)$ and $C_Y'$ into $\lambda_Y(T^\times)$. So there are homomorphisms $\rho\colon H_X\to T^\times$ and $\rho\colon H_Y\to T^\times$ such that $\theta_0(c)=\lambda_X(\rho(cC_X''))$ for $c\in C_X'$ and $\theta_0(c)=\lambda_Y(\rho(cC_Y''))$ for $c\in C_Y'$. Together they define a ring homomorphism $\rho\colon R\to T$. For $h\in H_X$ and $k\in H_Y$ equation \eqref{eq:aff} gives
\[
 f([h,k])=\ell\bigl((1-\rho(k))(\rho(h)-1)\bigr)=\ell\bigl(\rho((h-1)(k-1))\bigr),
\]
because $T$ has characteristic two. By additivity, $f(\phi(r))=\ell(\rho(r))$ for all $r\in I$.

Now we compute $\rho(h_s)$. Consider the path from $0$ given by the word $d_sx_2x_1x_2^{-1}x_1^{-1}d_s^{-1}$. After $d_s$, the coordinates in $D$ are the exponents in $s$, so the state is $s$. The steps $x_2$ and $x_1^{-1}$ are not active, because the coordinate of the partner is $0$. The steps $x_1$ and $x_2^{-1}$ are active. Hence $\rho(h_s)=(1+\kappa_{x_1}(s))(1+\kappa_{x_2}(s))^{-1}$. In the same way we find
\[
 \rho(k_s)=(1+\kappa_{y_1}(s))(1+\kappa_{y_2}(s))^{-1},\qquad \rho(m_s)=1+\kappa_{x_3}(s),\qquad \rho(n_s)=1+\kappa_{y_3}(s).
\]
In particular $\rho(h_{ij})=(1+a_i)(1+a_j)^{-1}$ and $\rho(k_{ij})=(1+b_i)(1+b_{\pi(j)})^{-1}$. Hence $\rho(\alpha_i)=1+a_i$ and $\rho(\gamma_i)=1+b_i$. Moreover $\rho(m_s-1)=\varepsilon_s$ for $s\in S_X$ and $\rho(n_s-1)=\varepsilon_s$ for $s\in S_Y$. Therefore $\rho(L\eta_{13})=\omega a_1b_3$, and
\[
 f(\zeta)=\ell(\omega a_1b_3)=1 .
\]
Hence $\zeta\ne0$, and $2\zeta=0$ was shown in Section~\ref{sec:relations}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
By Lemma~\ref{lem:value} the group $M=V/J$ has an element of order two. The graph $\Gamma$ is obtained from the graph of $B$ as in Proposition~\ref{prop:transfer}, with the subgroups $C_X,C_Y,C_Z$. So $A''/A'''$ has an element of order two. This group is the second derived subgroup of $G_{\Gamma,3}=A/A'''$. Since it is nontrivial, the derived length of $G_{\Gamma,3}$ is exactly three.
\end{proof}

\section{Larger derived length}\label{sec:doubling}

For a finite graph $\Gamma$ let $\wh\Gamma$ be the graph that has two vertices $v_1,v_2$ for each vertex $v$ of $\Gamma$, where $u_i$ and $v_j$ are adjacent if and only if $u$ and $v$ are adjacent in $\Gamma$. In particular $v_1$ and $v_2$ are not adjacent. Let $A=A_\Gamma$ and $\wh A=A_{\wh\Gamma}$.

\begin{lemma}\label{lem:double}
There are homomorphisms $\sigma\colon A\to\wh A'$ and $\psi\colon\wh A'\to A$ such that $\psi\sigma$ is the identity. For every $k\ge0$ the map $\sigma$ induces an injective homomorphism
\[
 A^{(k)}/A^{(k+1)}\longrightarrow\wh A^{(k+1)}/\wh A^{(k+2)} .
\]
\end{lemma}

\begin{proof}
If $u$ and $v$ are adjacent in $\Gamma$, then $u_1$ and $u_2$ commute with $v_1$ and $v_2$. So $\sigma(v)=[v_2,v_1]$ defines a homomorphism $\sigma\colon A\to\wh A'$.

To define $\psi$ we use Lemma~\ref{lem:paths} for the group $\wh A$, with labels in $A$. The positive $v_1$-step that starts at $z$ has label $v$ if $z_{v_1}=0$ and $z_{v_2}>0$, and label $1$ otherwise. All $v_2$-steps have label $1$. Let $u,v$ be adjacent in $\Gamma$. The labels of steps in the directions $u_1,u_2$ depend only on the coordinates of $u_1,u_2$ and lie in $\spn u$, and the corresponding statement holds for $v$. Since $u$ and $v$ commute in $A$, the assumptions of Lemma~\ref{lem:paths} are satisfied. Let $\psi$ be the resulting homomorphism $\theta_0\colon\wh A'\to A$. Of the four steps of the path from $0$ given by $v_2v_1v_2^{-1}v_1^{-1}$, only the second has a nontrivial label. The last step is the reverse of the positive $v_1$-step that starts at $0$, whose label is $1$. So $\psi(\sigma(v))=v$ for every vertex $v$, and $\psi\sigma$ is the identity.

Now $\sigma(A^{(k)})\le(\wh A')^{(k)}=\wh A^{(k+1)}$ for all $k$. If $w\in A^{(k)}$ and $\sigma(w)\in\wh A^{(k+2)}=(\wh A')^{(k+1)}$, then $w=\psi(\sigma(w))\in A^{(k+1)}$. This proves the last statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Let $\Gamma_3$ be the graph $\Gamma$ of Theorem~\ref{thm:three} and let $\Gamma_{n+1}=\wh{\Gamma_n}$ for $n\ge3$. Then $\Gamma_n$ has $19\cdot2^{\,n-3}$ vertices. By Theorem~\ref{thm:three}, Lemma~\ref{lem:double} and induction on $n$, the group $A_{\Gamma_n}^{(n-1)}/A_{\Gamma_n}^{(n)}$ has an element of order two. This group is the subgroup $G^{(n-1)}$ of $G=G_{\Gamma_n,n}$. Since it is nontrivial, $G$ has derived length exactly $n$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:three} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement concerns the explicit graph $\Gamma$ on $19$ vertices, the group $A$ presented by the commutation relations of $\Gamma$, and $G=A/A'''$. It asserts that two distinct generators commute in $G$ if and only if they are adjacent in $\Gamma$, that $G'''=1$, and that there is an element of $A''$ whose image in $G$ has order exactly two. The statement has no hypotheses. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It follows the same strategy as the proof given here but differs from it in several steps. For example, it uses characters of $A''$ instead of the Mayer--Vietoris sequence, and groups of $\F_2$-valued functions instead of the ring $T$. Theorem~\ref{thm:all} for $n\ge4$, Section~\ref{sec:doubling} and the remarks in the introduction have not been formalized. The files are available at \url{https://coldharvest.io/run/85}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote a note that reduces the problem to the group $W$ of \eqref{eq:W}, for one added vertex. It suggested ways to prove that $W$ is torsion-free, and noted that torsion there would give the opposite answer.
\item GPT-6.3 Astra, given that note, found the graph $\Gamma$ and wrote the proof of Theorem~\ref{thm:three} in run 85 of ColdHarvest, a public record of AI attempts on open problems. Claude Mythos 5.2 (Anthropic) reviewed the proof in the same run. The note and the proof are on the page of that run.
\item GPT-6.3 Astra wrote the Lean proof. Claude Fable 5.2 (Anthropic) compared the formal statement with the problem.
\item Claude Opus 5.6 (Anthropic) checked the steps of the proof, added the extension to all $n\ge3$ in Section~\ref{sec:doubling}, and drafted the text of this paper. GPT-6.3 Astra checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proof.

\subsection*{Earlier work}
The closest earlier work that we know of is the work of Timoshenko and coauthors on partially commutative metabelian groups, surveyed in \cite{PT21}, and the note of Henriksson~\cite{Hen26} on Problem 19.95, which was also produced with AI. We found no earlier answer to Problem 20.103 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}